\documentclass[10pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a5paper,inner=16mm,outer=16mm,top=19mm,bottom=19mm,headsep=5mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\W}{\widehat W}
\newcommand{\HH}{\widehat H}
\newcommand{\kk}{\Bbbk}
\newcommand{\Irr}{\operatorname{Irr}_{\mathrm{fd}}}
\newcommand{\modf}{\text{-}\mathrm{mod}_{\mathrm{fd}}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Adm}{\mathcal P}

\title[Least cyclotomic relations for affine BMW lifts]{Least cyclotomic relations for lifts of affine Hecke modules to affine BMW algebras}
\date{27 December 2026 \quad AI-generated research draft}
\begin{document}
\begin{abstract}
We give a criterion for a prescribed affine Hecke simple to occur in
a positive contraction layer of an affine BMW algebra with fixed
parameters. For positive residual rank, all labels occur if the
bilateral loop sequence is recurrent, and none occur otherwise.
In the recurrent case we construct fully faithful lifts of
finite-dimensional modules. We compute the minimal polynomial
of the first affine generator on each lift. It is the least
admissible multiple of the minimal polynomial on the given module
and is independent of the number of positive contraction steps.
The formula includes repeated roots and characteristic two.
\end{abstract}
\maketitle

\section{Introduction}
Rui's classification of finite-dimensional simple modules for
the affine Birman--Murakami--Wenzl (BMW) algebra passes through
cyclotomic quotients \cite{Rui}. A simple module of rank $n$
determines a contraction number $f$ and a simple affine Hecke
module of rank $n-2f$. In the integral setting the latter can be
labeled by an aperiodic multisegment. In the remark following
\cite[Theorem 1.2]{Rui}, Rui asks whether the admissibility
requirement can be met for a prescribed multisegment when
$0<f<\lfloor n/2\rfloor$.

We keep the ground field, the crossing and untwisting parameters
and \emph{all} loop evaluations fixed. The question is whether
one can vary the cyclotomic relation on the first strand to
realize the given label. Goodman \cite[Theorem 7.9]{Good}
relates the existence of some finite-dimensional representation
with nonzero contraction to a recurrence for the loop parameters.
Savage and Webster \cite[Section 7]{SW} study the recovery of
admissible divisors of a given cyclotomic polynomial from bubble
evaluations. Here we start with a polynomial that the required
cyclotomic relation must contain as a factor.

For an affine Hecke module $X$ of positive rank, let $h$ be
the minimal polynomial of its first affine generator. Our answer
has three parts.
\begin{enumerate}
\item In the recurrent case there is a unique least admissible
multiple $\Adm(h)$ in the divisibility order. Its formula
\eqref{least} separates reciprocal pairs of roots from two
exceptional factors determined by $q$.
\item Every simple $X$ then occurs in every permitted layer,
and the lifts extend to fully faithful functors on all
finite-dimensional modules. Without recurrence only the
Hecke quotient occurs. Theorem~\ref{main} also treats the
endpoint of residual rank zero.
\item For each positive number of steps the first generator
on the lift has minimal polynomial exactly $\Adm(h)$.
Consequently a specified cyclotomic quotient, even an
inadmissible one, realizes this lift precisely when its
defining polynomial is divisible by $\Adm(h)$
(Theorem~\ref{sharp}).
\end{enumerate}
We use the simple affine Hecke modules themselves as labels to
retain their eigenvalues on all spectral orbits. All references
to numbered results refer to the linked preprints.

\section{Preliminaries}
\subsection{Parameters and quotients}
Let $\kk$ be an algebraically closed field of arbitrary characteristic.
Fix $q,\rho\in\kk^\times$, $z=q-q^{-1}\ne0$ and
$\Omega=(\omega_j)_{j\ge0}$ with
\[
 \rho-\rho^{-1}=z(\omega_0-1).
\]
We use the presentation of $\W_n$ in
\cite[Definition 2.3]{Good}, with $y=y_1$ the first affine
generator, $g_i$ the crossings and $e_i$ the contractions.
In particular $g_i-g_i^{-1}=z(1-e_i)$,
$g_i e_i=\rho^{-1}e_i$, $e_i^2=\omega_0e_i$ and
$e_1y^j e_1=\omega_j e_1$ for $j>0$.
Thus $\rho$ is the inverse of Rui's untwisting scalar
$\varrho$. We take left modules throughout.

Write $\HH_n$ for the quotient by the ideal of the $e_i$.
This is the extended affine Hecke algebra in the normalization
$(g_i-q)(g_i+q^{-1})=0$. Set
$\W_1=\HH_1=\kk[y,y^{-1}]$ and $\HH_0=\kk$.
For any monic $P$ of positive degree with $P(0)\ne0$, write
\[
 W_n(P)=\W_n/(P(y)), \qquad H_n(P)=\HH_n/(P(y)),
\]
using two-sided ideals. A polynomial of degree $r$ is
\emph{admissible} if $y^j e_1$, $0\le j<r$, are independent
in $W_2(P)$. This is a condition on $P$ and the fixed parameters.
All modules and simple-module labels below are finite-dimensional.

\subsection{The bilateral sequence}
For $a\ge1$ define the negative moments recursively by
\begin{equation}\label{negative}
 \omega_{-a}=\rho^{-2}\omega_a+
 \rho^{-1}z\sum_{i=1}^{a-1}
 (\omega_{2i-a}-\omega_i\omega_{i-a}).
\end{equation}
Then $e_1y^b e_1=\omega_b e_1$ for every integer $b$.
Indeed, when $e_1\ne0$ this follows from
\cite[Lemma 7.5]{Good} by isolating $\omega_{-a}$ in
equation (7.2) there and using the relation for $\omega_0$.
When $e_1=0$ the equality still holds. We call the sequence
\emph{recurrent} if some monic $H(t)=\sum_{j=0}^d H_jt^j$
of positive degree with $H(0)\ne0$ satisfies
\begin{equation}\label{rec}
  \sum_{j=0}^d H_j\omega_{j+b}=0\qquad(b\in\mathbb Z).
\end{equation}
If $e_1$ acts nontrivially on a finite-dimensional module,
take $H$ to be the minimal polynomial of the invertible
operator $y$. Compressing $y^bH(y)=0$ between two copies of
$e_1$ proves \eqref{rec}. Likewise every admissible polynomial
satisfies \eqref{rec}, by compression in rank two.

\subsection{Generating functions}
Use expansions at infinity and write
\begin{align*}
 w(t)&=\sum_{a\ge0}\omega_a t^{-a},&
 w_-(t)&=\sum_{a\ge1}\omega_{-a} t^{-a},\\
 A(t)&=z w(t)+\rho^{-1}-\frac{zt^2}{t^2-1},&
 B(t)&=1+\frac{zt}{t^2-1}.
\end{align*}
Set $F=A/B$, so $F(\infty)=\rho$. No rationality is assumed
in these definitions.

\begin{lemma}\label{norm}
Under \eqref{rec} the series $w,w_-$ are rational functions,
$w_-(t)=-w(t^{-1})$ and $F(t)F(t^{-1})=1$.
\end{lemma}
\begin{proof}
The coefficient of $t^{-b}$ in the bilateral series
$H(t)(w(t)+w_-(t^{-1}))$ vanishes by \eqref{rec}.
Multiplication here is by a polynomial, so every coefficient
is a finite sum. The summand $H(t)w(t)$ has powers at most
$d$ and $H(t)w_-(t^{-1})$ has only strictly positive powers.
Each must therefore be a polynomial and their sum is zero.
This proves the assertions for $w,w_-$.

Put $K=1/(t^2-1)$. The recurrence defining the negative
moments gives
\begin{equation}\label{product}
 A(t)\big(zw_-(t)-\rho^{-1}-zK\big)=z^2K(1+K)-1.
\end{equation}
Indeed $A=\rho+z(w-\omega_0)-zK$. The constant terms
agree, and using $K=\sum_{j\ge1}t^{-2j}$ the coefficient
of $t^{-a}$ in the difference, for $a>0$, is
\[
 z\rho\omega_{-a}-z\rho^{-1}\omega_a+
 z^2\sum_{i=1}^{a-1}(\omega_i\omega_{i-a}-\omega_{2i-a}).
\]
Here the middle index $2i-a=0$ for even $a$ uses
$\rho-\rho^{-1}=z(\omega_0-1)$. The coefficient is zero by
\eqref{negative}. The second factor on the left of
\eqref{product} is $-A(t^{-1})$ and the right side is
$-B(t)B(t^{-1})$. Division gives the result.
\end{proof}

\section{The least admissible multiple}
All polynomials in this section are monic with nonzero
constant term. Products over roots count multiplicities. Set
\begin{align*}
 C(P)&=\prod_{P(v)=0}v,&
 J(P)(t)&=\prod_{P(v)=0}\frac{tv-1}{t-v},\\
 P^\vee(t)&=t^{\deg P} P(t^{-1})/P(0),&
 D_q(t)&=(t-q^{-1})(t+q).
\end{align*}
In particular $J(P)(\infty)=C(P)$,
$J(P)(t^{-1})=J(P)(t)^{-1}$ and $J(PP^\vee)=1$.

\begin{lemma}\label{test}
A positive-degree $P$ is admissible if and only if there exists
a monic divisor $d$ of $D_q$ such that
\[
 \deg(Pd)\ \text{is odd},\qquad J(Pd)=F .
\]
\end{lemma}
\begin{proof}
Write $\alpha=C(P)/\rho$. By
\cite[Definition 4.2, Remark 4.3 and Theorem 4.4]{Good} the
admissibility criterion is the identity
\[
 A(t)=(\alpha+b(t))J(P)(t),\quad
 b(t)=\begin{cases}
 zt/(t^2-1)&\deg P\text{ odd},\\
 -zt^2/(t^2-1)&\deg P\text{ even}.
 \end{cases}
\]
The permitted values of $\alpha$ and the corresponding
divisors $d$ are as follows.
\[
 \begin{array}{ccc}
 \deg P &\alpha& d\\ \hline
 \text{odd} & 1 & 1\\
 \text{odd} & -1 & D_q\\
 \text{even} & q & t-q^{-1}\\
 \text{even} & -q^{-1} & t+q
 \end{array}
\]
In every row $(\alpha+b(t))/B(t)=J(d)(t)$. To check this,
multiply numerator and denominator by $t^2-1$. The denominator
is $D_q$ and the numerators in order are
\[
 D_q,\quad -(t-q)(t+q^{-1}),\quad
 q^{-1}(t-q)(t+q),\quad -q(t-q^{-1})(t+q^{-1}).
\]
Thus an admissible $P$ has the required divisor. Conversely
$J(Pd)=F$ gives $C(P)C(d)=\rho$ at infinity, so
$\alpha=C(d)^{-1}$ as in the table. The parity requirement
places $d$ in the appropriate row. This proves the criterion
even when $D_q$ has a repeated root or signs coincide.
\end{proof}

\begin{proposition}\label{core}
The following conditions are equivalent.
\begin{enumerate}
\item The bilateral sequence is recurrent.
\item $F$ is rational and $F(t)F(t^{-1})=1$.
\item An admissible polynomial exists.
\end{enumerate}
Under these conditions there is a unique polynomial $R$ of odd
degree containing no pair of inverse roots and satisfying
$J(R)=F$. A pair at $v=v^{-1}$ means two copies of $v$.
The odd-degree solutions of $J(T)=F$ are precisely
\begin{equation}\label{class}
 T=R\,b b^\vee.
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{norm} proves the first implication. Assume the
second condition. At zero and infinity $F$ has neither a
zero nor a pole, since $F(\infty)=\rho\ne0$. At $v$ and
$v^{-1}$ its orders are opposite. In particular its order at
each fixed point of inversion is zero. Let $D$ be its monic
denominator in lowest terms. No two roots of $D$ are inverse
and $D$ has no fixed root. The poles of $J(D)$ are exactly
the roots of $D$ and the zeros are their inverses, with
multiplicity. Thus $F=\lambda J(D)$ for a constant
$\lambda$ satisfying $\lambda^2=1$.

If the characteristic differs from two and $\lambda=-1$,
append a factor $t+1$ to $D$. Then, in every characteristic,
append a factor $t-1$ if the result has even degree. This
produces $R$ because $J(t+1)=-1$ and $J(t-1)=1$.
For uniqueness, every solution without an inverse pair has
its nonfixed factors prescribed by the poles. The sign fixes
the multiplicity of $-1$ when $-1\ne1$, and parity fixes the
multiplicity of $1$. Cancelling all inverse pairs in any
odd-degree solution preserves both parity and $J$ and hence
gives $R$. The cancelled pairs are of the form $bb^\vee$.
The converse follows by multiplicativity.

Taking $d=1$ in Lemma~\ref{test} shows that $R$ is
admissible. The implication from the third condition to
the first follows from rank-two compression in Section 2.
\end{proof}

For each $a$, define $S(a)$ by the following multiplicities.
On an orbit $\{v,v^{-1}\}$ of size two, give both roots the
larger of their two multiplicities in $a$. At a fixed point
round the multiplicity up to the least even integer at least
as large. Thus $S(a)$ is the least polynomial of the form
$bb^\vee$ divisible by $a$. Indeed every such product has
equal multiplicities on pairs and even ones at fixed points,
and these conditions suffice by choosing one root per pair
and half the copies at each fixed point.

\begin{theorem}\label{leastthm}
Suppose the sequence is recurrent. For any $h$ put
\[
 a=\frac{h}{\gcd(h,R)},\qquad L=R S(a),
\]
\begin{equation}\label{least}
 \Adm(h)=\frac{L}{\gcd(L/h,D_q)} .
\end{equation}
If $h\ne1$ or $\Omega\ne0$, then $\Adm(h)$ is the least
admissible multiple of $h$ under divisibility. The formula
gives $1$ precisely when $h=1$ and $\Omega=0$.
\end{theorem}
\begin{proof}
By \eqref{class}, $L$ is the least odd-degree solution of
$J(T)=F$ divisible by $h$. Indeed $h\mid Rbb^\vee$ holds
exactly when $a\mid bb^\vee$. The factor removed in
\eqref{least} divides $L/h$, so $h\mid\Adm(h)$.
Putting that factor back completes $\Adm(h)$ to $L$.
Hence whenever $\Adm(h)$ has positive degree it is admissible
by Lemma~\ref{test}.

Let $P$ be any admissible multiple of $h$ and choose $d$ as in
Lemma~\ref{test}. Then $L\mid Pd$. Writing $m_v$ for the
multiplicity at $v$, we have
\[
 m_v(P)\ge\max\{m_v(h),\,m_v(L)-m_v(D_q)\}
            =m_v(\Adm(h)).
\]
This proves leastness.

If $\Adm(h)=1$ then $h=1$ and $R\mid D_q$. Since $R$ has
odd degree, $R=t-\rho$ with $\rho=q^{-1}$ or $-q$, by
evaluation of $J(R)$ at infinity. The even rows of the table
give $B J(R)=\rho^{-1}-zt^2/(t^2-1)$, so $w=0$.
Conversely, if $\Omega=0$ the parameter identity implies
$(\rho-q^{-1})(\rho+q)=0$. The same computation gives
$F=J(t-\rho)$ and hence $R=t-\rho$. Thus $\Adm(1)=1$.
\end{proof}

\begin{corollary}\label{cofinal}
Assume the bilateral sequence is recurrent. For any finite list
of finite-dimensional affine BMW or affine Hecke modules, possibly
of different ranks, there is a single admissible polynomial whose
cyclotomic relation holds on every module in the list.
\end{corollary}
\begin{proof}
Take $h$ to be the least common multiple of the minimal
polynomials of $y$ on all nonzero modules of positive rank.
If the list is empty take $R$. Otherwise $\Adm(h)$ works
by Theorem~\ref{leastthm}.
\end{proof}

\section{Contraction corners}
For an admissible $P$ we use the cyclotomic Kauffman category
of Gao, Rui and Song \cite[Theorem 1.15 and Corollary 6.22]{GRS}.
Its morphism spaces are finite-dimensional, $\End(0)=\kk$
and $\End(s)=W_s(P)$ for $s\ge1$, where $s$ denotes a row of
$s$ points. The cup $U\colon 0\to2$ and cap $V\colon 2\to0$
satisfy the zigzag identities. On the last two strands $UV$
represents $e_{s-1}$. The first dot represents $y$.
Tensoring on the right by identity strands descends to the
quotient since its defining ideal is a right tensor ideal.

To check the hypotheses, their $\delta$ equals $\rho$,
and $\rho/C(P)=\alpha^{-1}$ meets
\cite[Assumption 1.12]{GRS} by the table of Lemma~\ref{test}.
For $r=\deg P$ put $g(t)=1$ if $r$ is odd and $g(t)=-t$
otherwise. The formula of that lemma gives
\[
 w(t)=\frac{t^2}{t^2-1}-\frac{1}{z\rho}
 +\left(\frac{C(P)}{z\rho}+\frac{tg(t)}{t^2-1}\right)J(P)(t).
\]
This is the first series of \cite[Definition 1.13]{GRS}.
Substitution of $t^{-1}$ and negation give their second
series since $J(P)(t^{-1})=J(P)(t)^{-1}$,
$g(t^{-1})=g(t)^{-1}$ and $w_-(t)=-w(t^{-1})$ by rank-two
compression and Lemma~\ref{norm}.

\begin{lemma}\label{corner}
Let $P$ be admissible and $s\ge3$. In $W_s(P)$ set
$p_s=e_{s-1}e_{s-2}$. Then $p_s$ is idempotent and
\[
 W_{s-2}(P)\xrightarrow{\ \sim\ }p_sW_s(P)p_s,
 \qquad x\longmapsto (x\otimes 1_2)p_s .
\]
Here $1_j$ denotes the identity on $j$ strands. The quotient
by the ideal generated by $p_s$ is $H_s(P)$. These identifications
commute with passage from an admissible multiple of $P$ to $P$.
\end{lemma}
\begin{proof}
In this category put
\[
 i=1_{s-2}\otimes U,\qquad d=1_{s-3}\otimes V\otimes 1_1 .
\]
The zigzag identity gives $d\circ i=1_{s-2}$. In the composite
$e_{s-1}e_{s-2}$ the middle cup and cap on the last three
strands cancel by the other zigzag identity, so $i\circ d=p_s$,
where juxtaposition denotes composition. Thus $p_s^2=p_s$.
The maps $x\mapsto ixd$ and $a\mapsto dai$ are mutually
inverse algebra maps between the stated algebras. Moving a representative of
$x$ past the disjoint right-hand cup before taking the quotient gives
$ixd=(x\otimes1_2)p_s$.

The ideal of $p_s$ contains $p_se_{s-1}=e_{s-1}$ and hence
all $e_j$ by the relations $e_j e_{j+1}e_j=e_j$. Conversely
$p_s$ lies in their ideal. Setting them equal to zero gives
exactly $H_s(P)$ by the presentation. Every displayed map
uses the same generator words under a change of cyclotomic
polynomial, which proves compatibility.
\end{proof}

\begin{lemma}\label{two}
For admissible $P$ the simples of $W_2(P)$ consist of the
simples of $H_2(P)$ and one additional simple if and only if
some $\omega_a$ is nonzero.
\end{lemma}
\begin{proof}
Write $B=W_2(P)$ and $E=e_1$. By
\cite[Lemma 2.6]{Good}, $BE$ is spanned by $y^j E$ for
$0\le j<\deg P$. Thus $EBE$ is spanned by the corresponding
$\omega_j E$. If all moments vanish then $EBE=0$, so
$(BEB)^2=0$ and this ideal acts by zero on every simple
module. If $\omega_a\ne0$ for some $a\ge0$ then $u=\omega_a^{-1}Ey^a$
is a nonzero idempotent, $uE=E$ and $uBu=\kk u$.
The assertion now follows from the idempotent lemma below,
since the quotient by $BuB=BEB$ is $H_2(P)$.
\end{proof}

\begin{lemma}[Intermediate extension]\label{int}
Let $B$ be a finite-dimensional algebra, $p^2=p\in B$ and
$C=pBp$. For a left $C$-module $L$ put
\begin{align*}
 J_B(L)&=\operatorname{im}\Big(Bp\otimes_C L
       \longrightarrow \Hom_C(pB,L)\Big),\\
 bp\otimes l&\longmapsto
       \big(px\longmapsto (pxbp)l\big).
\end{align*}
This is a fully faithful functor, with $pJ_B(L)\simeq L$.
It induces a bijection from simples of $C$ to simples of $B$
on which $p$ acts nontrivially. For a surjection $B'\to B$
taking an idempotent $p'$ to $p$, the construction on a module
inflated from $C$ agrees with inflation of $J_B(L)$.
\end{lemma}
\begin{proof}
Give the Hom space the action $(b\varphi)(u)=\varphi(ub)$.
The displayed map is balanced and $B$-linear by associativity.
Applying $p$ identifies the map with the identity on $L$,
using evaluation at $p$ on the target. The image is generated
by its $p$-part. It has no nonzero submodule $N$ with $pN=0$,
since for $\varphi\in N$ one has
$\varphi(pb)=(pb\varphi)(p)=0$ for every $b\in B$.
A homomorphism of two images is determined by its restriction
to their $p$-parts, and each $C$-map extends by functoriality.
This proves full faithfulness.

For simple $L$ every nonzero submodule has full $p$-part and
hence equals the image. Conversely, for a simple $B$-module $M$
with $pM\ne0$, any nonzero $C$-submodule $L\subseteq pM$
generates $M$, so $pM=pBL=CL=L$. The composite
\[
 Bp\otimes_C pM \longrightarrow M
       \longrightarrow \Hom_C(pB,pM)
\]
is the displayed map, with arrows given by multiplication and
$m\mapsto(u\mapsto um)$. The first is onto and the second is
injective by simplicity. Thus $M\simeq J_B(pM)$.
Under a surjection $B'\to B$ the tensor source surjects onto
the old source and the old Hom target injects into the new
one by precomposition with $p'B'\to pB$. The new map is the
composite of these maps with the old one, proving compatibility.
\end{proof}

\section{The existence theorem}
For a $W_s(P)$-simple with $s\ge3$, stop at rank $s$ if
$p_s$ acts by zero. Otherwise replace it by its $p_s$-part
and continue at rank $s-2$. At rank two the extra simple of
Lemma~\ref{two} has residual rank zero, and a Hecke simple
has residual rank two. At rank one stop. The number of removed
pairs is $f$. This convention agrees with the contraction
number in \cite[(3.3)]{Rui}. Indeed, on left modules
$p_s M=e_{s-1}M$ by $p_se_{s-1}=e_{s-1}$. The normalized
idempotent used there has the same image since it is a scalar
multiple of $e_{s-1}$ or of $e_{s-1}$ times an invertible
crossing. Both corners act by the first $s-2$ strands on this
image. To pass from right modules one may first dualize
finite-dimensional vector spaces. The left action on the dual
of a right corner is then precisely the action on the image
of the same idempotent.

\begin{theorem}\label{main}
Fix $n\ge2$ and the parameters of Section 2.
\begin{enumerate}
\item If the bilateral sequence is not recurrent,
every finite-dimensional $\W_n$-module factors through $\HH_n$.
\item Suppose \eqref{rec} holds. Then
\[
 \Irr(\W_n)\ \longleftrightarrow\
 \coprod_{\substack{0\le f\le\lfloor n/2\rfloor\\
                  n-2f>0\ \mathrm{or}\ \Omega\ne0}}
 \{f\}\times\Irr(\HH_{n-2f}).
\]
For every allowed $f$ the bijection on that summand is induced
by a fully faithful functor
\[
 \HH_{n-2f}\modf\longrightarrow\W_n\modf .
\]
Any finite list of modules so obtained factors through one
common admissible quotient.
\end{enumerate}
\end{theorem}
\begin{proof}
The ideal of $e_1$ contains all contractions. If $e_1$ acts
nontrivially on a finite-dimensional module, let $h$ be the
minimal polynomial of $y$ on it. For every integer $b$,
\[
 0=e_1 y^b h(y)e_1
     =\Big(\sum_j h_j\omega_{j+b}\Big)e_1
\]
as operators. Hence \eqref{rec} holds, proving the first part.

In the second case admissible polynomials exist by
Proposition~\ref{core}. Fix one such $P$. At rank $s\ge3$,
Lemmas~\ref{corner} and \ref{int} partition the simples into
those inflated from $H_s(P)$ and those uniquely lifted from
$W_{s-2}(P)$. At rank two use Lemma~\ref{two}. At rank one
the algebra is $H_1(P)$. Induction therefore proves the formula
with cyclotomic algebras throughout. Moreover at residual rank
$m>0$ one first inflates an $H_m(P)$-module to $W_m(P)$.
At residual rank zero one starts with the intermediate
extension from $\kk$ along $u$ in Lemma~\ref{two}. For this
choice fix one index $a$ with $\omega_a\ne0$ independently
of $P$. Repeated intermediate extension at ranks at least
three yields the claimed fully faithful lift within the
cyclotomic quotient.

Given an affine Hecke module, Corollary~\ref{cofinal} puts it
in an admissible quotient. Inflate the resulting lift to
$\W_n$. Two choices give canonically isomorphic modules.
To see this, take a common admissible multiple and apply the compatibility
in Lemmas~\ref{corner} and \ref{int} at every step. These
identifications compose for chains of multiples because they
come from the quotient maps themselves. Equivalently, they
are uniquely specified by inducing the identity after all
contractions, by full faithfulness in a common quotient.
Define the lift of a morphism in any common quotient of
its source and target. The same compatibility gives independence
of choice and preserves composition. Full faithfulness follows
in that quotient since inflation along a surjection preserves
all Hom spaces.

Finally every finite-dimensional affine BMW simple also lies in
some admissible quotient by Corollary~\ref{cofinal}. It is
simple there and hence obtained by the construction. If two
lifts are isomorphic, pass to a common admissible quotient and
apply the classification for that quotient. The
contraction numbers and the residual Hecke simples agree.
The last assertion follows again from Corollary~\ref{cofinal}.
\end{proof}

\begin{corollary}\label{rui-answer}
For $0<f<\lfloor n/2\rfloor$, every aperiodic multisegment of
length $n-2f$ in the affine Hecke labeling used by Rui occurs
for the fixed affine BMW parameters if \eqref{rec} holds.
If \eqref{rec} fails, no such pair occurs.
\end{corollary}
\begin{proof}
Take the affine Hecke simple represented by the given label,
using its vector-space dual for a right-module labeling.
Apply Theorem~\ref{main} and the compatibility with contraction
above. The integral labeling is discussed in \cite{AJL,Rui}.
The construction applies to each prescribed simple independently
of the choice of multipartition representing it.
\end{proof}

\section{The exact first-strand relation}
The minimal polynomial records the largest Jordan block size
at each first-strand eigenvalue. The following
consequence of Goodman's reduction of semi-admissible
parameters will force minimality.

\begin{lemma}\label{goodred}
Let $n\ge2$, and let $M$ be a nonzero finite-dimensional
$\W_n$-module generated by the contraction ideal $I$ in the
sense that $IM=M$. The minimal polynomial $Q$ of $y$ on $M$
is admissible.
\end{lemma}
\begin{proof}
Regard $M$ as a $W_n(Q)$-module and write $I_Q$ for the image
of $I$. The element $e_1$ acts nontrivially since it generates
$I$. The map $W_2(Q)\to W_n(Q)$ on the first two strands
therefore has nonzero image on $e_1$.

In $W_2(Q)$ let $Q_0$ be the monic generator of the ideal
\[
 \{b\in\kk[t]\mid b(y)e_1=0\}.
\]
Then $Q_0\mid Q$ and $\deg Q_0>0$. If the degrees are equal
the required independence follows at once. Otherwise the data
are $\deg Q_0$-semi-admissible in the sense of
\cite[Section 5]{Good}. The torsion-freeness assumption there
holds over a field, and we can order the root list of $Q$
with the roots of $Q_0$ first. By \cite[Lemma 5.5 and
Proposition 5.11]{Good}, $Q_0$ is admissible and the quotient
map
\[
 W_n(Q)\longrightarrow W_n(Q_0)
\]
is an isomorphism on the ideals generated by $e_{n-1}$.
These are the contraction ideals. Its kernel $K_0$ thus
satisfies $K_0 I_Q\subseteq K_0\cap I_Q=0$. Since
$I_Q M=M$, this implies $K_0 M=0$. In particular $Q_0(y)$
annihilates $M$, contrary to the minimality of $Q$.
\end{proof}

\begin{theorem}\label{sharp}
Assume \eqref{rec} and fix $f>0$, $m=n-2f\ge0$ as allowed
in Theorem~\ref{main}. Let $X$ be any nonzero finite-dimensional
$\HH_m$-module. Write $h$ for the minimal polynomial of $y$
on $X$ when $m>0$, and put $h=1$ when $m=0$. For the lift
$M$ of $X$ to rank $n$, the minimal polynomial of $y$ on $M$
is $\Adm(h)$. In particular, for every monic $P$ of positive
degree with $P(0)\ne0$,
\[
 M\text{ factors through }W_n(P)
 \quad\Longleftrightarrow\quad \Adm(h)\mid P.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{leastthm} applies since $m=0$ requires
$\Omega\ne0$. Construct the lift using $\Adm(h)$, which is
admissible and divisible by $h$. Its first generator then has
minimal polynomial $Q$ dividing $\Adm(h)$.

Every intermediate extension is generated by its idempotent
part, as proved in Lemma~\ref{int}. The idempotent at the last
step is $p_n$ for $n\ge3$ or $u$ for $n=2$, and in each case
it belongs to the contraction ideal. Thus $IM=M$ and
Lemma~\ref{goodred} shows that $Q$ is admissible.

At every reduction from rank $s\ge3$ the lower-rank generator
acts on $p_s M_s=e_{s-1}M_s$ by restriction of $y$, where
$M_s$ denotes the module at that step. Indeed the corner
image is $yp_s$ by Lemma~\ref{corner}, and $y$ commutes with
$e_{s-1}$. Iterating along the construction gives $h\mid Q$
for $m>0$, while for $m=0$ this is automatic. Leastness in
Theorem~\ref{leastthm} implies $\Adm(h)\mid Q$. The two
divisibilities prove equality, from which the quotient test
follows by the defining relation.
\end{proof}

\begin{remark}
For $f=0$ the minimal polynomial stays $h$. For $f>0$ the
extra factors in \eqref{least} can be necessary even for
rank-one input. For example, over $\mathbb C$ take $q=2$,
$\rho=3$ and prescribe $w$ by $A=BJ(t-3)$. The value at
infinity gives the required $\omega_0$ and
Proposition~\ref{core} gives $R=t-3$. For $h=(t-5)^b$,
$b\ge1$, formula \eqref{least} yields
\[
 \Adm(h)=(t-3)(t-5)^b(t-1/5)^b.
\]
For $h=t-2$, the factor $t-1/2$ in $S(h)$ is removed by
$D_q$, giving $\Adm(h)=(t-3)(t-2)$. Both inputs occur by
taking $y$ to be a single Jordan block over $\HH_1$.
\end{remark}


\begin{thebibliography}{9}
\bibitem{AJL}
S.~Ariki, N.~Jacon and C.~Lecouvey,
\emph{The modular branching rule for affine Hecke algebras of type A},
Adv. Math. \textbf{228} (2011), 481--526.
\ax{0808.3915}.
\bibitem{GRS}
M.~Gao, H.~Rui and L.~Song,
\emph{A basis theorem for the affine Kauffman category and its cyclotomic quotients},
J. Algebra \textbf{608} (2022), 774--846.
\ax{2006.09626}.
\bibitem{Good}
F.~M.~Goodman,
\emph{Remarks on cyclotomic and degenerate cyclotomic BMW algebras},
J. Algebra \textbf{364} (2012), 13--37.
\ax{1011.3284}.
\bibitem{Rui}
H.~Rui,
\emph{On the classification of finite dimensional irreducible modules for affine BMW algebras},
Math. Z. \textbf{275} (2013), 389--401.
\ax{1206.3771}.
\bibitem{SW}
A.~Savage and B.~Webster,
\emph{Bubbles in the affine Brauer and Kauffman categories},
J. Aust. Math. Soc. \textbf{120} (2026), 243--286.
\ax{2408.07000}.
\end{thebibliography}
\end{document}